\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Ground-state queries and critical droplets in the Gaussian Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Edwards-Anderson model, spin glass, ground states, critical droplets, query complexity, computability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25470547}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\supp}{supp}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Ground-state queries and critical droplets\\in the Gaussian Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
How much of a spin glass must one inspect to determine a single
ground-state bond product? In the zero-field Gaussian Edwards--Anderson
model on $\Z^d$, $d\ge2$, even an adaptive procedure reading exact
couplings anywhere in the lattice needs more than $n$ distinct queries
with probability at least $1/[32(n+3)]$ at zero error,
counting nontermination as infinite cost. It may return
any sign attained in a ground state. Almost sure termination is possible
exactly when the ground-state pair is almost surely unique.
We also give an algorithm for the stationary joint law of the disorder
and one spin sample. On the square lattice, a small interval of flip
energies under this law recovers each finite critical droplet probability
with an explicit error bound, common to all stationary excitation laws
satisfying the stated consistency and locality assumptions. The probability of closure by
any given step is computable. Eventual closure on computable traces
promised to lie in the support is as hard as the halting problem.
This last statement leaves the probability of escape undetermined.
\end{abstract}

\section{Information at one bond}

Consider the nearest-neighbor edges $E$ of $\Z^d$, $d\ge2$, with
independent standard normal couplings $J_e$. A spin configuration
$\sigma\in\{-1,1\}^{\Z^d}$ has bond products
$\sigma_e=\sigma_x\sigma_y$ for $e=\{x,y\}$. The energy term is
$-J_e\sigma_e$, with no external field. Write $\sigma^S$ for the
configuration with the spins of $S$ reversed and $\partial S$ for
the edges with exactly one end in $S$. For finite $S$ the energy
change is twice
\[
 E_S(\sigma)=\sum_{e\in\partial S}J_e\sigma_e .
\]
A ground configuration has $E_S(\sigma)\ge0$ for every finite $S$.
Bond products determine the pair $\{\sigma,-\sigma\}$ by multiplication
along paths. We use the same notation for products and flips of a pair.

\subsection{Computing a possible product}

Fix $b=\{0,e_1\}$, with $e_i$ the coordinate unit vectors. A procedure
may query the exact real value of any coupling. Its choices and answer
can be arbitrary measurable functions of its observations and an
independent random seed. We require only that, almost surely, whenever
the procedure answers, some ground configuration has the reported
product at $b$. Let $T$ count distinct queried edges up to the answer,
with $T=\infty$ on nontermination.

\begin{theorem}\label{th:query}
Every such procedure satisfies
\begin{equation}\label{eq:tail}
 \Prob(T>n)\ge \frac{1}{32(n+3)},\qquad n=0,1,\ldots .
\end{equation}
There exists an almost surely terminating procedure if and only if
almost surely there is just one ground-state pair. Even then the mean
query count is infinite. In a centered cube of radius $R$ with free
boundary or fixed boundary spins, \eqref{eq:tail} holds for the
finite-volume problem up to $n=R-3$, giving mean cost $\Omega(\log R)$.
These statements also hold for any common symmetric atomless coupling
law of unbounded support.
\end{theorem}

Chatterjee \cite[Theorem~7 and \S2.7]{Chat} proved an inverse side
length lower bound on the probability that varying boundary spins
changes a central bond product. For the centered radius-$r$ box
used below, the parallel-face estimate of \cite[Theorem~A(i) and
\S1.2]{face} gives $1/[8d(r+1)]$, stronger than our auxiliary
ambiguity estimate in dimensions two and three.
A procedure may look arbitrarily far away on its first query.
The connection to the number of queries is that each ambiguous
concentric box requires a query \emph{within its shell}. An untouched
shell can enforce any choice of boundary spins up to reversal.
We give a square-loop version of the gauge argument to keep track
of constants and to treat prediction with error as well.

\subsection{Recovering the response to a constraint}

There is a unique stationary joint law of $J$ and one sampled
ground configuration \cite[Theorem~1]{stationary}. Here stationarity
means invariance under simultaneous translations. Write $\mu$ for
its projection to disorder and the sampled pair $\alpha$. The law
is computable, as we show in Section~\ref{sec:stationary}. Uniqueness
of this law by itself says neither that the pair given $J$ is
deterministic nor that all ground configurations at $J$ agree up to
reversal. These two properties lead to different tests for convergence
of periodic ground states.

On $\Z^2$ consider the two pairs $\alpha^+,\alpha^-$ obtained by
prescribing the product at $b$ to be $+1,-1$, respectively, using
the same exterior data. We work with stationary excitation laws
satisfying X1--X4 of \cite[Definition~10.2]{droplets}, recalled in
Section~\ref{sec:excitation}. These include subsequential limits of
periodic boxes. A finite critical droplet of shape $S$ means that
$\alpha^-=(\alpha^+)^S$. Its probability $p_S$ averages over the
disorder and all excitation data. Let $\phi$ denote the standard
normal density.

\begin{theorem}\label{th:recover}
For each finite $S\subset\Z^2$ with $b\in\partial S$, put
$k=|\partial S|$. Under every such excitation law, for $\delta>0$,
\begin{equation}\label{eq:window}
 0\le
 \frac1\delta\,\E_\mu\!\left[
 \frac{\ind\{\alpha_b=+1,\ 0<E_S(\alpha)<\delta\}}{\phi(J_b)}
 \right]-p_S
 \le 2(k-1)\norm{\phi}_\infty\,\delta .
\end{equation}
Thus $p_S$ is the same for all these laws and is computable uniformly
in $S$. The joint law of $(J_{E\setminus\{b\}},\alpha^+,\alpha^-)$
restricted to this shape is also the same. The periodic probabilities
of each fixed finite shape converge to $p_S$ along the full sequence.
\end{theorem}

The pair $\alpha$ reveals only one side of a change at $b$.
Varying $J_b$ exposes the other side at a threshold. The reciprocal
density in \eqref{eq:window} converts probability into length along
this coordinate. A wrong shape can contribute only if a second edge
is close to a threshold of its own. This gives the error bound.

The dual edges where the two pairs disagree form a single simple
polygon in the finite case. Otherwise the trace through $b^*$ runs
forever. Sections~\ref{sec:reconstruction} and~\ref{sec:support}
show how to compute finite closure probabilities, why a finite
trace cannot certify escape at zero error, and how the halting
problem arises on exceptional computable inputs.

\section{The cost of a possible ground-state answer}

Write $Q_r=[-r,r]^d\cap\Z^d$, $S_r=Q_r\setminus Q_{r-1}$ and
$H_r$ for the set of edges with both ends on $S_r$. For $r\ge2$,
pin the spins on $S_r$ arbitrarily and maximize the score
$\sum J_e\sigma_e$ over the interior, summing over edges touching
$Q_{r-1}$. Let $B_r$ be the event that the resulting product at $b$
depends on the pins.

\begin{lemma}\label{lem:nesting}
Almost surely $B_r$ decreases with $r$, and $\bigcap_{r\ge2} B_r$
is the event that both products occur at $b$ in ground configurations.
\end{lemma}
\begin{proof}
Two different interiors with the same pins differ on an edge product,
since equality of all products would propagate the spin ratio $+1$
from the shell. A tie requires a nontrivial linear equation in
independent atomless couplings. We may discard all ties simultaneously
over the countably many boxes and pin choices. A larger optimizer
restricts to an optimizer with the induced pins, since any improvement
inside the smaller box would improve the larger one. The same holds
for a ground configuration. Conversely, extend optimizers arbitrarily
to the lattice and take a convergent subsequence as radii tend to
infinity. Each finite flip inequality holds eventually and passes to
the limit. This gives existence and, on the intersection, a separate
ground configuration for each sign.
\end{proof}

\begin{lemma}\label{lem:shell}
For each sound procedure, almost surely on the event that it answers
and $B_r$ occurs, it has queried an edge of $H_r$.
\end{lemma}
\begin{proof}
Fix a sign $a$. The event of answering $a$ without touching $H_r$
is measurable in the other couplings and the seed. Indeed one can
simulate with fixed dummy values on $H_r$ and check avoidance.
The event $B_r$ also ignores $H_r$. On their intersection choose,
from the same information, the first pin vector $\tau$ in a fixed
ordering giving $-a$.

Let $K=\sum_{e\in\partial S_r}|J_e|$, counting both sides of the
shell. Conditionally there is positive probability that every
$e=\{x,y\}\in H_r$ has sign $\tau_x\tau_y$ and magnitude exceeding
$K$. A configuration violating any of these products gains more than
$2K$ in internal score on resetting the shell to $\tau$ and loses at
most $2K$ elsewhere. Since $S_r$ is connected for $d\ge2$, every
ground configuration must have shell spins $\pm\tau$. Reversal
preserves the optimized product, so all give $-a$. The transcript
is unchanged. A positive probability of the intersection would
therefore contradict soundness. Take both answers and all radii.
\end{proof}

\begin{lemma}\label{lem:loop}
For $r\ge2$ we have $\Prob(B_r)\ge1/[32(r+1)]$.
\end{lemma}
\begin{proof}
For each $f=\{x,x+e_i\}$ use $x+Q_r$ to predict the bond product.
Use the common product over all pins when it exists and
$\operatorname{sgn} J_f$ otherwise. Under a gauge change
$J_{uv}\mapsto h_u h_v J_{uv}$, $h_u\in\{-1,1\}$, the prediction
is multiplied by $h_xh_{x+e_i}$ almost surely. The corresponding
change of spins transports all choices of pins and preserves scores.

Multiply the predictions around the perimeter of $[0,L]^2$ in the
first two coordinates, with $L=4r+4$. Reverse every direction-one
coupling from $x$ to $x+e_1$ with $x_1=L/2$ and $x_2\le L/2$.
The law is unchanged. Each bottom box sees the gauge that changes
sign across $x_1=L/2+1/2$. The top boxes lie above the cut and both
vertical sides miss it. Exactly one predicted sign reverses, at the
bottom crossing. Thus the product is negative with probability $1/2$.
Every spin configuration has perimeter product $+1$. By existence of
a ground configuration, at least one box must be ambiguous on this
event. The $4L$ ambiguity probabilities are equal by lattice symmetry,
giving $\Prob(B_r)\ge1/(8L)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:query}]
On $B_{n+2}$ the $n+1$ disjoint edge sets $H_2,\dots,H_{n+2}$
must all be queried before an answer, by Lemmas~\ref{lem:nesting}
and~\ref{lem:shell}. Lemma~\ref{lem:loop} gives \eqref{eq:tail}.
For radius $R$ the same shell replacement is allowed whenever
$r<R$, with either boundary convention. Sum the tail bounds.

Almost sure termination excludes $\bigcap_r B_r$ up to a null
event. By lattice symmetries and countability, almost surely all
ground configurations then agree on every product. Conversely, if
there is just one pair almost surely, test increasing radii until
all pins agree. At each radius the finitely many strict comparisons
can even be resolved by increasing the precision of the couplings.
The procedure terminates almost surely by Lemma~\ref{lem:nesting}.
\end{proof}

Applying the search at every bond gives a translation-equivariant
finitary rule for the product field under uniqueness. It reconstructs
the pair without selecting a spin representative. For observations of
edges touching $Q_{r-1}$, $r\ge2$, the smallest possible tail of the
stopping radius is exactly $\Prob(B_r)$. The search attains this tail
and a stop within those observations misses $H_r$. The same lower
bound holds for a radius certifying that the observations determine the
answer almost surely, since on $B_r$ the two choices of pins can each
be enforced with positive conditional probability.

\section{The stationary sample and its conditional law}\label{sec:stationary}

Return to standard Gaussian couplings. For $0\le\beta<\infty$ require
the spin law in every finite interior, given $J$ and the outside spins,
to have weights proportional to the exponential of $\beta$ times the
score on edges touching the interior. For $\beta=\infty$ require
support on ground configurations. With the prescribed disorder
marginal there is exactly one stationary joint law $\nu_\beta$ at
each $\beta$, by \cite[Theorem~1]{stationary}, since the normal
density is even and log-concave. The projection of $\nu_\infty$
to pairs and disorder is $\mu$. Write $\kappa_J$ for the conditional
law of the pair given $J$.

\begin{proposition}\label{prop:prediction}
Every predictor of $\alpha_b$ under $\mu$ using only couplings in
$Q_r$ and independent randomness has error probability at least
$1/[32(r+1)]$ for $r\ge2$.
\end{proposition}
\begin{proof}
The stationary law inherits lattice isometries by uniqueness.
Apply independent fair vertex signs to both spins and couplings by
the gauge transformation in Lemma~\ref{lem:loop}. This preserves
stationarity, the coupling marginal and ground stability. By
uniqueness the resulting law is the original one, and the random
signs absorb any fixed gauge. Thus the law is gauge invariant.
The conditional mean of a product given the box couplings transforms
by the endpoint signs almost surely, for each fixed gauge. Predict
by its sign, resolving a zero by the sign of the coupling. This
minimizes the conditional error even among randomized predictions.
The loop argument now reverses the product of these predictions,
using only finitely many boxes and gauges. A negative loop entails
at least one error against the sampled pair. The equal optimal risks
therefore sum to at least $1/2$ around the loop.
\end{proof}

\subsection{Effective bounds from boundary spins}

A real is computable if rational approximations with any prescribed
positive rational error can be produced algorithmically. We compute
joint laws on finite spin patterns and rational coupling rectangles.
A computable finite $\beta$ is supplied by approximations of this
kind, with a separate flag for $\infty$.

\begin{theorem}\label{th:compute}
The law $\nu_\beta$ is computable uniformly in $d$ and $\beta$.
The same algorithm computes expectations of uniformly computable
cylinder functions with specified finite support, effective absolute
bound and effective Lipschitz bound in the couplings.
\end{theorem}
\begin{proof}
First take such a function $F$ with a Lipschitz bound. Let $I_R$
be the translations placing its support, including both endpoints
of each coupling, in $Q_{R-1}$. Include the origin in the support
for this convention. For sufficiently large $R$ put
\[
 \overline F_R=|I_R|^{-1}\sum_{x\in I_R} F\circ\theta_x ,
 \qquad
 L_R=\E\min_\tau\langle\overline F_R\rangle_{R,J}^\tau,\quad
 U_R=\E\max_\tau\langle\overline F_R\rangle_{R,J}^\tau ,
\]
where $\theta_x$ views the configuration and disorder from $x$.
Brackets use spins pinned to $\tau$ on $S_R$ and the finite Gibbs
law inside, or the unique optimizer at $\infty$. Stationarity and
conditioning on the disorder and exterior give
$L_R\le\nu_\beta(F)\le U_R$.

Choose a measurable maximizing pin vector before drawing the spins
and choosing a uniform root in $I_R$. Extend the disorder by its
original infinite field and the exterior spins arbitrarily. View
both from this independent root. The laws are tight by the common
disorder marginal and compactness of spin space. Every limit is
stationary since the relative symmetric difference of $I_R$ and
each fixed translate tends to zero. The probability that any fixed
window meets the boundary tends to zero. At finite $\beta$ the
interior conditional expectation identities thus pass to the limit
against bounded continuous local tests of the disorder and exterior
spins, using continuity of the finite Gibbs kernel. Such tests
determine the identities for the whole exterior. At $\infty$ each
finite-flip inequality is closed and holds with probability tending
to one. Uniqueness identifies every limit with $\nu_\beta$. This
proves $U_R\to\nu_\beta(F)$, and minimizing pins give the same
conclusion for $L_R$.

Each endpoint is computable. Truncate the finitely many Gaussians
using a union bound and the bound on $F$. At finite $\beta$ the
finite sums of exponential weights, their positive normalizations
and the finitely many extrema have effective continuity bounds on
the compact region. Integrate on rational grids with computable
Gaussian cell masses. At $\infty$, for each pin vector remove cells
meeting a score-tie hyperplane between distinct interiors. These
proper rational hyperplanes can be tested for intersection with
closed rational cells, and refinement makes the total discarded
mass arbitrarily small. On the remaining cells each optimizer is
fixed. In both cases the algorithm searches for a certified error
below the desired tolerance. Rectangular indicators can be handled
by continuous piecewise linear upper and lower approximations since
the prescribed coupling marginal bounds the mass of thin strips
about their faces. Finally search the two endpoint bounds for a
certifiably small gap. This needs no rate of approach to stationarity.
\end{proof}

Another way to see the role of uniqueness at zero temperature is the
effective compactness principle of \cite[Proposition~2.4.1(1,3)]{GHR}.
Encode each Gaussian by applying the normal quantile to a uniform
binary expansion. Regard the joint cylinder probabilities of digits
and spins as variables in $[0,1]$. Impose consistency, normalization,
the iid fair digit marginal and stationarity by rational linear
constraints. Set a cylinder probability to zero whenever rational
enclosures of the finitely many relevant quantiles certify a strict
energy decrease for a finite flip on that cylinder. Enumerating flips
and refining prefixes enumerates constraints covering every violation
away from the null endpoint and binary ambiguity sets. Consistency
gives a probability law, and the encoding is invertible almost surely.
Thus the full system has exactly one solution. Minimizing and maximizing
a given coordinate over successively longer finite lists of constraints
uses only finite rational linear programs. Compactness makes these
bounds converge to that coordinate.

\subsection{Two tests for uniqueness}

Let $D_i=\alpha_{\{0,e_i\}}$. Use the following increasing sequence of
finite partitions $\mathcal F_m$ generating the disorder field.
Divide $[-m,m)$ into dyadic intervals of mesh
$2^{-m}$, adding two unbounded intervals, for each of the first $m$
couplings in a computable enumeration. We also write $\mathcal F_m$
for the generated sigma field. Put
\[
 q_m=\sum_{i=1}^d \E_\mu\big[\E_\mu(D_i\mid\mathcal F_m)^2\big],
 \qquad q(1)=\sum_{i=1}^d \E_\mu\big[\E_\mu(D_i\mid J)^2\big].
\]

\begin{proposition}\label{prop:tests}
The defect $d-q(1)$ is upper semicomputable. The following tests
each have a universal then an existential block of integer quantifiers
over a computable predicate, hence are $\Pi^0_2$ upper bounds
uniformly in $d$.
\begin{align*}
 \kappa_J\text{ is a point mass a.s.}
  &\iff \forall k\ge1\ \exists m\quad d-q_m<2^{-k},\\
 \text{there is just one ground pair a.s.}
  &\iff \forall k\ge1\ \exists r\ge2\quad \Prob(B_r)<2^{-k}.
\end{align*}
Under the first condition there are computable finite sign tables on the
partition labels predicting the sampled products with arbitrarily small
prescribed error. From approximations to the couplings these tables
can be evaluated almost surely.
\end{proposition}
\begin{proof}
Each cell $A$ has computable positive mass and contributes
$\E_\mu[D_i\ind_A]^2/\Prob(A)$ to the $i$th summand of $q_m$.
By Theorem~\ref{th:compute} these numbers are computable, and
$L^2$ martingale convergence gives $q_m\uparrow q(1)$. Thus the
defect can be approximated from above. It is the sum of the mean
conditional variances. Vanishing makes every product deterministic
given $J$ by stationarity and countability, which determines the pair.
For the second test use Lemma~\ref{lem:nesting} and lattice symmetry.
Each $\Prob(B_r)$ is computable by the finite hyperplane procedure
above. Strict comparisons of computable reals can be confirmed when
true, so the confirmation time fits in the existential block.

For a conditional binary mean $a$ the minimum error is
$(1-|a|)/2\le(1-a^2)/2$. Given an error tolerance, search for $m$
with $d-q_m$ below twice the tolerance. A finite sign table on the
cells now achieves strictly smaller error than required. Run the
strict error tests for all tables in parallel to find one, avoiding
the need to decide if any conditional mean vanishes. Translate the
predictors and divide the error budget for a finite list of products.
The Gaussian couplings almost surely avoid all dyadic endpoints,
so increasing the input precision eventually determines each label.
\end{proof}

The tests provide no hardness lower bound for the dimension-indexed
questions. Computing joint probabilities also avoids assuming a
computable version of the conditional kernel.

\subsection{Periodic boxes on one disorder field}

Identify opposite sides periodically on the vertex set $Q_L$ of
side $2L+1$. Use the coupling $J_{\{x,x+e_i\}}$ for the torus edge
starting at $x\in Q_L$ in direction $i$, including when it wraps.
Use this same infinite $J$ for all $L$. Extend the optimizing pair
$Y_L$ periodically to the lattice. It is unique almost surely by
the finite score comparison modulo reversal. A pair cylinder
specifies finitely many bond products.

\begin{theorem}\label{th:tori}
For every pair cylinder $U$ and disorder event $A$,
\begin{equation}\label{eq:stable}
 \E[\ind_A\ind_{\{Y_L\in U\}}]\longrightarrow
 \E[\ind_A\kappa_J(U)].
\end{equation}
Along each fixed deterministic subsequence, almost surely the local
cluster set contains $\supp\kappa_J$. If $\kappa_J$ is non-Dirac
with positive probability, local convergence fails almost surely
along each such subsequence. If $\kappa_J$ is almost surely Dirac,
there is local convergence in probability to its pair and a computable
increasing subsequence with almost sure local convergence.
\end{theorem}

For context, Newman's empirical construction \cite[Theorem~4.11,
Lemma~B.2 and Proposition~B.6]{Newman} allows passage to a further
subsequence of sizes and a subsequence of empirical sample counts
to recover the conditional weak limit almost surely. Applied to
the uniform measure on each finite ground pair and projected to
bond products, this also gives the support inclusion once the
joint limit is identified. We use a direct event argument and give
an effective selection in the point-mass case.

\begin{proof}
Lift each pair with a fair choice of global sign. Joint laws with
$J$ are tight. On every fixed window and its fixed translate, for
large $L$ the couplings agree with their torus counterparts away
from the seam. Torus translation symmetry gives stationarity of
any joint limit. Finite flips pass to the limit as before. Thus
the limit is $\nu_\infty$. This proves \eqref{eq:stable} first for
rational coupling rectangles, whose boundaries are null. Approximate
any $A$ in probability by finite unions of such cylinders. The same
marginal bounds both approximation errors.

Fix a deterministic subsequence. Take $A$ to be the event of only
finitely many visits to $U$ along it. The left side tends to zero,
so $\kappa_J(U)=0$ almost surely on $A$. Apply this to a countable
base. Every supported pair has arbitrarily late visits in every
neighborhood and is therefore a cluster point. Covariance of
$\kappa_J$ holds simultaneously for all translations almost surely
by uniqueness of conditional distributions. The non-Dirac event is
invariant modulo null sets and thus has probability zero or one
by ergodicity of the iid field. The asserted failure follows when
the support has at least two points. The exceptional set may depend
on the subsequence.

If $\kappa_J$ is Dirac, take the events $\{\kappa_J(U)=a\}$ for
$a=0,1$ in \eqref{eq:stable}. This gives convergence in probability
of each indicator to $\kappa_J(U)$. At stage $j$ predict the first
$j$ products of the limiting pair in a computable enumeration, with
error probability below $2^{-j-2}$ for the whole list, by
Proposition~\ref{prop:tests}. Search in parallel over larger sizes
for a torus disagreeing with that table with probability below
$2^{-j-1}$. These probabilities are computable by finite Gaussian
integration. Convergence in probability guarantees success. The
errors against the limit are summable, so Borel--Cantelli gives
simultaneous local convergence.
\end{proof}

If all ground configurations agree up to reversal almost surely,
compactness gives almost sure convergence for the full sequence,
indeed for any exhaustion on which every fixed finite flip eventually
satisfies the correct inequality. Conditional concentration alone
in the proof above does not rule out exceptional sizes.

For a scheme with uniformly computable finite-window change
probabilities, let $p(f,N,M)$ be the probability that the product
at bond $f$ takes both signs among sizes $N,\ldots,M$. Almost sure
local convergence has the $\Pi^0_3$ upper bound
\begin{equation}\label{eq:changes}
 \forall f,k\ge1\ \exists N\ \forall M\ge N\qquad p(f,N,M)\le2^{-k},
\end{equation}
where $f$ ranges over a bond enumeration. Indeed the supremum over
$M$ is the probability of any change from $N$ onward. The corresponding
events decrease to infinitely many changes. The precision quantifier
for the weak inequality joins the final universal block. For our tori
only finitely many common Gaussian coordinates enter each test.

\section{Excitations and the dual trace}\label{sec:excitation}

We work henceforth in dimension two. For the half-plane formulation
of excitation data and the one-bond threshold see Arguin, Damron,
Newman and Stein \cite[Definition~2.3, Lemma~2.4 and
Proposition~2.5]{ADNS}. We use the full-lattice hypotheses of
\cite[Definition~10.2]{droplets}, including the locality condition X4.

For each finite connected vertex set $A$, also allowing $\varnothing$,
let $\widetilde\Sigma_A$ consist of spin assignments modulo simultaneous
reversal. Write $E(A)$ for its internal edges and $\partial_{\rm in} A$
for the vertices of $A$ with a neighbor outside. The data $\omega_A$
consist of a full-lattice pair $\alpha_A^\eta$ for each assignment
$\eta$ and real exterior energy differences $\Delta_A(\eta,\eta')$.
Set
\[
 H_A(\eta)=-\sum_{e\in E(A)}J_e\eta_e,\qquad
 \Phi_A(\eta,\eta')=\Delta_A(\eta,\eta')+H_A(\eta)-H_A(\eta').
\]
An excitation law here is a joint law of $J$ and these countably many
data with the given disorder marginal. We assume the following
relations almost surely, with independence understood in law.
\begin{description}
\item[X1.] $\alpha_A^\eta|_A=\eta$ and
$\Delta_A(\eta,\eta')+\Delta_A(\eta',\eta'')=\Delta_A(\eta,\eta'')$.
\item[X2.] $J_{E(A)}$ is independent of $(\omega_A,J_{E\setminus E(A)})$.
\item[X3.] For $B\subset A$ among the allowed sets, take an assignment
$\xi$ on $B$. If $\zeta$ strictly minimizes $\Phi_A(\cdot,\rho)$
among extensions of $\xi$, for any fixed reference $\rho$, then
$\alpha_B^\xi=\alpha_A^\zeta$. For two such minima $\zeta,\zeta'$
extending $\xi,\xi'$ we have
$\Phi_B(\xi,\xi')=\Phi_A(\zeta,\zeta')$.
\item[X4.] If $A\ne\varnothing$ and two assignments agree on
$\partial_{\rm in} A$ modulo simultaneous sign, their exterior
difference is zero and their full pairs agree on
$(\Z^2\setminus A)\cup\partial_{\rm in} A$ modulo one simultaneous sign.
\end{description}

Stationarity refers to translations of all data together with $J$.
Periodic excitation laws are obtained by constrained minimization
on tori, storing the energy differences after removing internal
terms. Every sequence of increasing tori admits a further weakly
convergent subsequence with X1--X4 by
\cite[Lemma~10.4 and Proposition~10.5]{droplets}. Translation
invariance of the limit follows on fixed translated windows by torus
symmetry, including each fixed finite collection of constraints.

For clarity we give the consequences used in the calculation
\cite[Lemma~11.1, Proposition~11.3 and Lemma~11.5]{droplets}.
Fix a reference $\rho$ in each $A$ and put
$F_A(\eta)=H_A(\eta)+\Delta_A(\eta,\rho)$, so differences are
$\Phi_A$ by X1. Almost surely there are no ties. Distinct assignments
differ on an internal edge by connectedness, and X2 leaves the
coupling there independent with a density after conditioning on
$\omega_A$ and all other couplings. X3 therefore gives the free
minimum for the empty-set datum $\alpha$ and both constrained minima
for the datum on the endpoints of $b$. An interior flip changes $F_A$
by twice its boundary sum by X4. The corresponding full pair changes
by precisely the same flip, since representatives agreeing on the
exterior and inner boundary then have their relative sign fixed
inside. Thus $\alpha$ is a ground pair, with joint law $\mu$ under
stationarity after lifting by a fair sign and applying
\cite[Theorem~1]{stationary}.

Write $B$ for the endpoints of $b$ and identify assignments on $B$
with their product. Set $\alpha^\pm=\alpha_B^{\pm1}$ and
$C=\Delta_B(+1,-1)/2$. The tuple $(J_{E\setminus\{b\}},\alpha^+,
\alpha^-,C)$ is independent of $J_b$ by X2. If $\zeta_\pm$ are the
minima with the indicated products in a larger box $A$, then
\begin{equation}\label{eq:sectors}
 F_A(\zeta_+)-F_A(\zeta_-)=2(C-J_b),\qquad
 \alpha=\begin{cases}
 \alpha^+ & J_b>C,\\
 \alpha^- & J_b<C .
 \end{cases}
\end{equation}
The equality case is null. Local changes preserving the product at
$b$ cannot lower the energy of either constrained pair, by using an
$A$ with the changes strictly inside.

Choose representatives and form their sitewise product $u_x$.
The two sign classes of $u$ are defined up to interchange. Their
common edge boundary consists of the disagreements
$\alpha_e^+\ne\alpha_e^-$. We use the finite-component theorem
\cite[Theorem~C(c)]{droplets}. For atomless iid couplings and X1--X4,
any finite connected component of either class is the whole class,
has $b$ on its boundary and in dimension two has connected complement.

\begin{lemma}\label{lem:trace}
The dual disagreement graph is either a single simple polygon through
$b^*$ or acyclic. In the latter case any fixed pairing of edges at
degree four gives a self-avoiding double ray through $b^*$. For each
finite $S$ with $b\in\partial S$ the shape event is exactly the
event that every edge of $\partial S$ disagrees, almost surely.
\end{lemma}
\begin{proof}
If all edges of $\partial S$ disagree, every sign component meeting
$S$ is trapped there. One is therefore a whole class with connected
infinite complement. The complement cannot meet $S$, so the class is
$S$. The converse follows by flipping.

The product of the overlap edge signs around a plaquette is $+1$,
so dual degrees are even. A simple dual cycle encloses a nonempty
finite set of primal sites and consists precisely of their boundary
duals. By the first assertion that set is the whole finite class,
so the cycle accounts for every disagreement. Conversely a finite
class gives a nonempty finite even graph and hence a cycle.
In the acyclic case continue at degree two along the other edge
and at degree four along the prescribed partner. In either direction
there is no stopping or backtracking. A revisit, including a meeting
of the two halves, would create a cycle.
\end{proof}

For the loop and doubly infinite path description in the half-plane
see \cite[proof of Corollary~2.9, between (14) and (15)]{ADNS}.
Orient $b^*$ once and for all. The trace follows this edge and its
successors, for example pairing north with east and south with west
at degree four. Its length at closure counts edges around the polygon.
Closure is independent of the pairing. In the infinite case the lemma
does not exclude other branches or components.

\section{Recovering a finite droplet}\label{sec:reconstruction}

We prove Theorem~\ref{th:recover}. The one-bond calculation conditions
on the two constrained states and the threshold, as in the integration
in \cite[\S2.3, equations (11)--(13)]{ADNS}. For a specified atom
of the positive pair, \cite[Theorem~5.1(vii) and Proposition~7.1(i)]{droplets}
expresses its weight on the positive branch through the cumulative
threshold mass. Here we need a quantitative bound on the contribution
from states that almost realize the prescribed flip.

\subsection{The gap and the small interval}

Fix a finite $S$ with $b\in\partial S$. Choose a box $A$ containing
$S$ and the ends of $b$ strictly inside. In the negative sector compare
the trial assignment $(\zeta_+)^S$ to $\zeta_-$. By X4 and
\eqref{eq:sectors} their half-energy gap is
\begin{equation}\label{eq:gap}
 \begin{aligned}
 G&=\tfrac12\big(F_A((\zeta_+)^S)-F_A(\zeta_-)\big)\\
  &=E_S(\alpha^+)+C-J_b
   =C+\sum_{e\in\partial S\setminus\{b\}}J_e\alpha_e^+\ \ge0 .
 \end{aligned}
\end{equation}
The gap vanishes exactly on the shape event. Indeed equality identifies
the assignments by strict minimality. X3 identifies the associated
full pairs and X4 glues the flip to the unchanged exterior. The converse
follows by restriction. This is the finite equality criterion of
\cite[Theorem~C(a)]{droplets} written from the positive sector.

Condition on the tuple independent of $J_b$ in \eqref{eq:sectors},
so that $G$ is fixed. On the positive branch, $t=J_b>C$ and
$E_S(\alpha)=t-C+G$. Integrating first in $t$ gives
\[
 \frac1\delta\,\E_\mu\!\left[
 \frac{\ind\{\alpha_b=+1,\ 0<E_S(\alpha)<\delta\}}{\phi(J_b)}
 \right]
 =\E\left[\frac1\delta\int_C^\infty
          \ind\{0<t-C+G<\delta\}\,dt\right]
 =\E(1-G/\delta)_+ .
\]
Nonnegativity justifies the calculation despite the reciprocal
density. The term at $G=0$ is $p_S$. The rest is bounded by
$\Prob(0<G<\delta)$.

On $G>0$ some $e\in\partial S\setminus\{b\}$ agrees in both pairs
by Lemma~\ref{lem:trace}. The trial therefore has the opposite
product from $\zeta_-$ at $e$. For each fixed such candidate edge,
minimize $F_A$ subject to $b=-1$ and separately to $e=+1$ and
$e=-1$, where constraints refer to products. Both choices are
possible since two distinct lattice edges form a forest. The two
minimum values are
\[
 a_+-J_e,\qquad a_-+J_e .
\]
The intercepts use only $\omega_A$ and couplings other than $J_e$.
Thus $C_{e\mid-}=(a_+-a_-)/2$ is independent of $J_e$ by X2.
The least excess half-energy for the wrong product is
$|J_e-C_{e\mid-}|$, at most $G$ whenever the trial has that product.
A union bound over fixed edges gives
\[
 \Prob(0<G<\delta)
 \le \sum_{e\in\partial S\setminus\{b\}}
       \Prob\big(|J_e-C_{e\mid-}|<\delta\big)
 \le 2(k-1)\norm{\phi}_\infty\,\delta .
\]
In particular no conditioning on the choice of an agreeing edge
is needed.

This proves \eqref{eq:window}. We may multiply its integrand by
any measurable $h(J_{E\setminus\{b\}},\alpha)\in[0,1]$ if we replace
$p_S$ by $\E[h(J_{E\setminus\{b\}},\alpha^+)\ind_{\{G=0\}}]$.
The factor is constant throughout the positive branch of the integral.
Sending $\delta$ to zero determines these restricted measures from
$\mu$. On the shape event $\alpha^-$ is the specified flip, so this
also gives the claimed joint restriction.

\subsection{Computation and periodic limits}

Choose rational $\delta>0$ small enough for the error in
\eqref{eq:window}. For $R>\delta$, truncating to $|J_b|\le R$
loses at most
\[
 \Prob\left(\sum_{e\in\partial S\setminus\{b\}}|J_e|\ge R-\delta\right)
 \le(k-1)\Prob\left(|J_b|\ge\frac{R-\delta}{k-1}\right).
\]
Indeed the small interval forces the displayed sum on the discarded
part, and conditionally the normalized interval length is at most one.
The right side can be made effectively small. On the retained part the
integrand including normalization is bounded by $1/(\delta\phi(R))$.
For each spin pattern its only possible discontinuities are on
finitely many proper hyperplanes. They have zero mass by the
coupling marginal regardless of the spins. Use rational rectangular
partitions, bounding undecided cells by the full range, with the
other finitely many coordinates also truncated using this bound
and Gaussian tails. The reciprocal density has an effective modulus
on the compact interval. Theorem~\ref{th:compute} computes the joint
cell masses, so we can refine until the integrated bounds certify the
required precision. This gives uniform computation of $p_S$.

For periodic boxes the convergence of fixed-shape and contour-size
probabilities along a subsequence with a weak excitation limit is
\cite[Theorem~C(d-i,d-ii)]{droplets}. To see the local nature of
the shape test, recall finite-volume connectivity
\cite[Lemma~3.1]{AH} and \cite[Lemma~12.1]{droplets}. On a torus
a sign component without $b$ on its boundary could be flipped
in both sectors. Its boundary products in the two states are
opposite, so the two energy changes cannot both be strictly positive.
Thus every component has $b$ on its boundary and there is just one
of each sign. For large tori the same cylinder as in
Lemma~\ref{lem:trace} therefore tests the fixed shape, with the
exterior component reaching outside the fixed finite set.
Every subsequence has a further excitation limit. The estimate
\eqref{eq:window} identifies the same shape probability in each
such limit, giving full-sequence convergence. This completes
the proof of Theorem~\ref{th:recover}.

\begin{proposition}\label{prop:length}
The probability of closure by step $n$ is uniformly computable in
$n$ and common to all stationary X1--X4 laws. Eventual closure
probability is lower semicomputable and escape probability upper
semicomputable. If closure is almost sure, a length giving any
prescribed positive rational tail tolerance can be found effectively.
\end{proposition}
\begin{proof}
Enumerate the finitely many simple polygons through $b^*$ of length
at most $n$. Their interiors give disjoint shape events, so sum
the corresponding $p_S$. The sums increase to the closure probability
and admit increasing rational lower approximations. Under almost
sure closure, search until a lower bound exceeds one minus the
tolerance.
\end{proof}

For each fixed step bound these probabilities are also the limits
from periodic boxes, since any such short closed contour in a
sufficiently large torus lifts to a planar cycle. Here the volume
limit precedes the limit in the step bound.

\section{Finite observations and exceptional inputs}\label{sec:support}

\subsection{Forcing closure}

Strong local couplings can control a critical contour. Compare the
blocking construction in \cite[proof of Corollary~2.9, after (14)]{ADNS}
and the single-site results of \cite[Proposition~3.3]{AH} and
\cite[Theorem~G]{droplets}. For Gaussian couplings we can prescribe
the entire finite polygon.

\begin{proposition}\label{prop:observations}
Every simple dual polygon through $b^*$ has positive probability.
A zero-error procedure observing only the oriented trace, or only
the couplings by coordinate queries, cannot stop and declare escape
with positive probability. In either model an almost surely
terminating, almost surely correct decision exists if and only if
closure is almost sure.
\end{proposition}
\begin{proof}
The primal interior $S$ and exterior of a simple dual polygon are
connected. Otherwise a component would give a nonempty proper
subcut of the polygon whose dual would have even degrees, impossible
for a simple cycle. Join all exterior neighbors of $S$ by a finite
connected set $K$ in the exterior. In each of $S,K$ take a spanning
tree, empty for a singleton. Require positive tree couplings, each
larger than the sum of absolute values of all remaining edges incident
to $S\cup K$ except $b$. These strict requirements have positive
Gaussian probability. In either sector both trees can be aligned
with relative sign prescribed by $b$. Repairing any broken tree edge
this way would strictly improve the energy by a finite change.
Thus $u$ is constant on each tree with opposite signs across $b$.
All of $\partial S$ disagrees and Lemma~\ref{lem:trace} applies.
Rectangles of width one realize every even length at least four.

A finite prefix of an escaping trace lies on a double ray. In a
larger dual square containing the prefix strictly inside, extend
both ends along the ray to their first vertices outside. They are
distinct. Join them simply in the connected exterior, meeting the
extended path only at the ends. The resulting simple polygon has
the same directed prefix and positive probability. Even with an
independent seed, a positive probability of declaring escape after
a finite trace would give some such prefix with a positive measure
of seeds accepting it, hence positive error. The argument uses only
trace observations. A degree-four vertex in the entire disagreement
graph would itself certify escape.

For coupling queries fix the finite set of edges read on a stopping
event. Far enough away choose a primal square circuit enclosing $b$
whose incident edges miss that set. Force a positive spanning tree
of the circuit to dominate all remaining incident couplings in the
same sense as above. In each sector the circuit aligns. The overlap
is constant there, trapping the opposite sign at one end of $b$
inside the circuit. This forces closure. For a fixed queried set,
the event of stopping with exactly that set and declaring escape
depends only on its values and the seed. It is independent of this
positive-probability forcing event. There are countably many finite
sets, so a sound escape declaration has probability zero. If closure
is almost sure the constant answer suffices.
\end{proof}

\subsection{A fixed free-square selection on computable inputs}

The next result concerns individual points of topological support.
Use the product topology on the couplings, pairs and real threshold,
with pairs read by bond products. A name is a program supplying any
requested coordinate, to arbitrary rational accuracy for a real and
exactly for discrete data. Encode a closed trace with a fixed terminal
symbol thereafter. A set is computably enumerable (c.e.) on a promise
domain if a procedure halts exactly on its positive instances among
the promised names. Completeness below uses computable many-one
reductions producing valid names.

\begin{theorem}\label{th:support}
For every stationary Gaussian X1--X4 law, closure is c.e.-complete on
computable names promised to lie in the support of the trace law.
The same holds for names in the support of the joint law of
$(J,\alpha^+,\alpha^-,C)$. From couplings alone, closure for the
selection by limits of centered free squares is halting-hard even
on a family with values in $\{-2,-1,1,2,8\}$ where both constrained
limits exist.
\end{theorem}
\begin{proof}
On valid traces one can wait for closure. From paired data one can
follow the trace by finitely many product queries at each step.
For the reduction take $b$ from $(0,0)$ down to $(0,-1)$ and orient
$b^*$ east. For a machine with index $i$ put $T=t+1$ if it first
halts after $t$ steps on empty input, and $T=\infty$ otherwise. Let
\[
 S=\{(x,0):0\le x\le T\}.
\]
Use $+8$ off $\partial S$ and at $b$. On the remaining cut assign
the following couplings, writing $s_x=(-1)^x$.
\begin{itemize}
\item The upward edge at $x$ has value $s_x$, doubled at $x=T$
when $T$ is finite.
\item The downward edge at $x\ge1$ has value $-s_x$.
\item The left end edge has value $-1$. The right end edge, if
present, has value $-s_T$.
\end{itemize}
Each coordinate needs only a bounded simulation to test membership
and the terminal correction, uniformly in $i$.

In the free square $Q_R$, $R\ge1$, both $S\cap Q_R$ and its complement
in the square are connected. For $R\ne T$ the sum of the cut couplings
other than $b$ in the square is zero. The upward term at zero cancels
the left end, the other upward and downward terms cancel in pairs,
and the terminal correction cancels the right end when present.
At $R=T<\infty$ the right end is outside, and we omit this single
radius.

For each prescribed product at $b$ take spins constant on each side.
Any competitor breaking $m\ge1$ edges off the cut loses $16m$ in
internal score. Its cut score apart from $b$ has magnitude at most
$2m+5$. Indeed the sequence of upward products changes sign at most
$m$ times, since a change requires a broken horizontal edge in one
of the two rows at that position. Each constant run contributes at
most one in absolute value to the alternating sum before the terminal
correction. The downward sequence starting at one gives the same
bound $m+1$. The correction and the two ends add at most three.
Since $2m+5<16m$, such a competitor loses strictly. Connectivity
settles $m=0$. Thus the sector optima are unique modulo reversal and
their threshold is zero at every retained radius.

Their limits are the all-plus pair and its flip on $S$, including
when $S$ is a ray. Both are uniformly computable. The ordinary
free-square limit is the all-plus pair since $J_b=8$. This statement
specifies a selection only. The resulting trace follows a rectangle
when $T<\infty$ and the boundary of a half-infinite strip otherwise,
so it closes exactly on halting.

It remains to check joint support. Fix any finite-coordinate
neighborhood of these data and take a larger retained square.
Perturb the internal couplings slightly, preserving both strict sector
optima and making the free threshold $C_R$ as close to zero as
desired by continuity. Write $g>0$ for the smaller full energy gap
to any other assignment in the two sectors and $L$ for the sum of
absolute couplings leaving the square. Require $2L<g$ and $L$ as
small as desired. These restrictions have positive probability.
Replacing the square in either constrained pair by the appropriate
optimum costs at most $2L$ across the boundary, so the observed
restrictions must already be those optima. Now use the opposite
optimum as a trial in each direction, inside a still larger box.
By X3 the two sector minima there differ by $2(C-J_b)$, and X4
computes each trial change from just the square and its outgoing
edges. The two inequalities give
\[
 |2(C-J_b)-2(C_R-J_b)|\le2L .
\]
This puts the threshold and all prescribed coordinates in the
neighborhood. Every finite trace prefix is determined by finitely
many products, giving support for the trace as well. The construction
therefore reduces the halting problem to closure on each stated
domain.
\end{proof}

The promises concern total valid names. The argument gives no general
semidecision procedure from couplings alone. These spatially varying
computable disorders form a Gaussian null family. The reduction concerns
infinite inputs and does not determine whether escape has positive
probability for iid Gaussian couplings.

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}